\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{array,booktabs,longtable,calc}
\usepackage[margin=20mm]{geometry}
\usepackage[hidelinks]{hyperref}
\title{Tate complexes and Chinburg's third invariant from signed Artin values}
\author{Ma Yicen}
\date{January 3, 2027\\ \small Conditional proof / Research draft}
\begin{document}
\maketitle
\begin{abstract}
We give a proposed proof of the number field case of
Chinburg's \(\Omega_{3}\) conjecture conditional on the weight-zero
assertions of OpenAI's preprint XV.A. We build the main comparison from
units, local Brauer groups and the global fundamental class, before
completion. At the prime 2 we identify the map from the infinite places
by detecting it in high cohomological degrees. The cup action separates
the real places of each intermediate field. This yields the markings
needed for the locally free class group, without invoking a general
equivalence with the equivariant Tamagawa number conjecture.

\end{abstract}

\textbf{Main theorem.} Assume the signed rationality and simultaneous
integral basis assertions stated in §10 below, with the comparisons
specified there. Then for every finite Galois extension \(L/K\) of
number fields with group \(G\),
\[\Omega_{3}(L/K) = W(L/K)\quad\text{ in }\quad\operatorname{Cl}\left( {\mathbb{Z}}\lbrack G\rbrack \right)\text{ . }\]
Wild ramification and the full 2-primary part are included.

\subsection*{Scope of the argument}

We use Theorems 1.1 and 1.2 of XV.A at \(h = 0\) over \(\mathbb{Q}\),
with Proposition 2.2 and the regular coefficient conventions in XV. This
paper does not verify that series. The implication is a research
argument open to independent checking. In particular the comparison
below is derived in §§1--9.

The proof has three parts. Sections 1--5 identify the integral
two-extension using the two fundamental classes of class field theory.
Sections 6--9 compare its completions with ordinary compact support,
including the markings of both cohomology groups. Sections 10--15 apply
the signed bases and compute the resulting class by reduced norms.

The distinction matters because Breuning--Burns, Remark 4.5, record an
issue of convention in an earlier comparison with the equivariant
Tamagawa number conjecture. Their Proposition 4.4(iii) on the image in
the class group does not have this ambiguity. We use the latter
statement. No vanishing in the full relative group is claimed here.

\section*{1. Statement of the integral comparison}

For the comparison let \(L/{\mathbb{Q}}\) be totally imaginary and
Galois, \(G = \operatorname{Gal}(L/{\mathbb{Q}})\), \(n = |G|\). A
sufficiently large finite set \(S\) of places of \(\mathbb{Q}\) includes
infinity and all ramified places. Section 4 gives an explicit
enlargement, independent of \(p\), that is harmless for the Tate class.
Write \(S_{f}\) for the finite part and put
\[U = {\mathcal{O}}_{L,S}^{\times},\quad Y = {\mathbb{Z}}\left\lbrack S(L) \right\rbrack = Y_{f} \oplus Y_{\infty},\quad X = \ker\left( Y\overset{\operatorname{aug}}{\rightarrow}{\mathbb{Z}} \right)\text{ . }\]
Here \(S(L)\) consists of the places of \(L\) over \(S\). All
\(S\)-class groups used below vanish. Write \(P_{S}\) for the two-term
Tate object with \(H^{0} = U\), \(H^{1} = X\) representing the canonical
element
\(\alpha_{3} \in \operatorname{Ext}_{{\mathbb{Z}}\lbrack G\rbrack}^{2}(X,U)\).
It is perfect. In the convention of Breuning--Burns §4 its Euler class
is \(\Omega_{3}(L/{\mathbb{Q}})\).

For \(p \in S_{f}\) use continuous cochains for the extension unramified
outside \(S(L)\). Write \(K\) for the fiber of restriction of
\({\mathbb{Z}}_{p}\)-cochains to all places over \(S\), using ordinary
cochains at infinity. Our convention, also used for other fibers, is
\[\operatorname{fib}(f)^{i} = A^{i} \oplus B^{i - 1},\quad d(a,b) = (da,fa - db)\quad(f:A \rightarrow B)\text{ . }\]
Thus the local insertion into \(K\lbrack 1\rbrack\) is positive. Write
\(D^{\ast} = \operatorname{RHom}_{{\mathbb{Z}}_{p}}\left( D,{\mathbb{Z}}_{p} \right)\)
with contragredient action.

\textbf{Comparison theorem.} One can use a single choice of integral
markings on the Tate object, independent of \(p\), such that
\[{\mathbb{Z}}_{p} \otimes P_{S} \simeq K^{\ast}\lbrack - 2\rbrack\quad\text{ in }\quad D\left( {\mathbb{Z}}_{p}\lbrack G\rbrack \right)\text{ . }\quad(1)\]
With the Tate triangle of §5 and the boundary of §9.3, the degree-1
pairing is the negative of the coordinate pairing of \(X_{p}\) with
local constants modulo diagonal constants. It becomes positive in (14).
In degree 0 it sends \(a \in U_{p}\) to the functional on compact degree
2 given by cup with the Kummer class of \(a\), compact argument first.
We require the marking statements only over \({\mathbb{Q}}_{p}\), which
suffices for determinants.

Subscripts \(p\) on finitely generated groups denote scalar extension.
The allowed change of markings consists of a single integral sign in
identifying an extension with a connecting arrow. It never changes the
underlying Euler class. In particular no signs indexed by primes are
allowed. We will also use (1) with \(S\) enlarged by a new prime.

\section*{2. The two arrows in the Tate construction}

Put \(J = \prod_{w \in S(L)}L_{w}^{\times}\), \(C = J/U\), writing all
abelian groups additively when taking complexes. As the \(S\)-class
group vanishes, these are the quotients of the \(S\)-idèles and the
idèle class group by the same product of unit groups away from \(S\).
The discarded product is cohomologically trivial for every subgroup.
Indeed, outside \(S\) the decomposition groups are unramified cyclic,
the unit norms are onto and Hilbert 90 on units follows from the
existence of an invariant uniformizer. Apply periodicity and Shapiro.
Cohomology of a finite group commutes with these products.

In particular \(H^{1}(H,C) = 0\) for every subgroup \(H\) of \(G\), and
\(H^{2}(G,C)\) is cyclic of order \(n\) with generator the global
fundamental class \(\alpha_{1}\). Let
\(\alpha_{2} \in \operatorname{Ext}_{G}^{2}(Y,J)\) be the class whose
components under Shapiro are the images of the local fundamental classes
in the corresponding coordinates. Here and below
\(\operatorname{Ext}_{G}\) means Ext over the integral group ring until
completion. We normalize local invariants to give \(1/|G_{w}|\) for a
local fundamental class.

\subsection*{2.1. Recovering the kernel class}

View \(\mathcal{X} = (Y \rightarrow {\mathbb{Z}})\) and
\(\mathcal{J} = (J \rightarrow C)\) as objects in the abelian category
of arrows of \(G\)-modules. They are epimorphisms. The natural map
\[\operatorname{Ext}_{\operatorname{Arr}}^{2}\left( \mathcal{X},\mathcal{J} \right) \rightarrow \operatorname{Ext}_{G}^{2}(Y,J) \oplus \operatorname{Ext}_{G}^{2}({\mathbb{Z}},C)\quad(2)\]
is injective with image the compatible pairs in
\(\operatorname{Ext}_{G}^{2}(Y,C)\). In fact, for arrows
\(A = \left( A_{0} \rightarrow A_{1} \right)\) and
\(B = \left( B_{0} \rightarrow B_{1} \right)\), derived Hom is the fiber
of the difference of the two compositions
\[\operatorname{RHom}_{G}\left( A_{0},B_{0} \right) \oplus \operatorname{RHom}_{G}\left( A_{1},B_{1} \right) \rightarrow \operatorname{RHom}_{G}\left( A_{0},B_{1} \right)\text{ . }\]
Resolve \(A\) by the sum of
\(\left( A_{0}\overset{1}{\rightarrow}A_{0} \right)\) and
\(\left( 0 \rightarrow A_{1} \right)\), with kernel
\(\left( 0 \rightarrow A_{0} \right)\), and use the two evaluation
adjunctions. For (2) the preceding obstruction group is
\(\operatorname{Ext}_{G}^{1}(Y,C) = \prod_{w}H^{1}\left( G_{w},C \right) = 0\),
with one \(w\) per orbit.

Global reciprocity gives the pair
\(\left( \alpha_{2},\alpha_{1} \right)\). Its unique lift \(\alpha\)
maps under the derived fiber functor to \(\alpha_{3}\). To check the
identification with Tate's definition, compute derived Hom first over
\(\mathbb{Z}\). The difference of compositions is onto because \(Y\) is
free and \(J \rightarrow C\) is onto. Thus only the ordinary group of
commutative squares remains. Taking \(H^{2}(G, - )\) and restricting
those squares to kernels gives exactly Tate's construction (Kottwitz,
Lemmas 6.2--6.3). Quotienting out the units away from \(S\) was the
identity on the kernel \(U\).

\section*{3. Localizing the multiplicative group}

Write \(D_{0} = {\mathbb{Q}}/{\mathbb{Z}}\). For a complex \(T\) with
only \(H^{0} = A\) and \(H^{2} = B \otimes D_{0}\), where \(B\) is a
lattice, its truncation triangle defines
\[k_{T}:\left( B \otimes D_{0} \right)\lbrack - 2\rbrack \rightarrow A\lbrack 1\rbrack\text{ . }\]
The sequence \({\mathbb{Z}} \rightarrow {\mathbb{Q}} \rightarrow D_{0}\)
gives a boundary
\(\delta:D_{0} \rightarrow {\mathbb{Z}}\lbrack 1\rbrack\). There is a
unique \(b_{T} \in \operatorname{Ext}_{G}^{2}(B,A)\) such that, on
shifting by 2,
\[k_{T}\lbrack 2\rbrack = b_{T}\lbrack 1\rbrack \circ \left( 1_{B} \otimes \delta \right)\text{ . }\quad(3)\]
Indeed \(\operatorname{Ext}_{G}^{j}(B \otimes {\mathbb{Q}},A) = 0\) for
\(j \geq 2\). Compute over \(\mathbb{Z}\) first. Only degrees 0 and 1
occur, both rational vector spaces, and taking finite group invariants
is then exact. All boundary conventions in (3) refer to the same
triangle.

Let \(V_{S} = \operatorname{Spec}{\mathcal{O}}_{L,S}\), and put
\[A = R\Gamma_{\operatorname{\text{ét}}}\left( V_{S},\mathbb{G}_{m} \right),\quad B_{f} = \bigoplus_{w \mid S_{f}}R\Gamma(L_{w},\mathbb{G}_{m}),\quad J_{\infty} = \prod_{w \mid \infty}L_{w}^{\times},\]
\[B^{0} = B_{f} \oplus J_{\infty}\lbrack 0\rbrack,\quad D = \operatorname{cofib}\left( A \rightarrow B^{0} \right),\quad D_{f} = \operatorname{cofib}\left( A \rightarrow B_{f} \right)\text{ . }\]
The superscript on \(B^{0}\) is a label. At a complex place higher
cohomology vanishes. Use the natural equivariant objects obtained by
pullback along automorphisms, with localization into all completions
over a place at once. Equivalently compute with functorial resolutions
on the étale sites of the finite covers. The maps are equivariant also
under pullback to a larger normal field. No splitting of the absolute
Galois group is involved.

Here are the cohomology groups, where
\(X_{f} = \ker\left( Y_{f} \rightarrow {\mathbb{Z}} \right)\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2106}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2632}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.5264}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Object & \(H^{0}\) & \(H^{2}\) \\
\(A\) & \(U\) & \(X_{f} \otimes D_{0}\) \\
\(B^{0}\) & \(J\) & \(Y_{f} \otimes D_{0}\) \\
\(D\) & \(C\) & \(D_{0}\) \\
\end{longtable}

Here one uses Hilbert 90,
\(\operatorname{Pic}\left( V_{S} \right) = 0\), and the Brauer
localization exact sequence for a totally imaginary field with a finite
prime removed (Milne, ADT II.2.2(a)). In degree 2 the last map is the
sum of local invariants. The inclusion of \(U\) into the finite
coordinates is injective. Hence \(D_{f}\) also has \(H^{2} = D_{0}\) and
\(H^{0} = J_{f}/U\), where \(J_{f}\) is the finite part of \(J\). There
is a triangle
\(J_{\infty} \rightarrow D \rightarrow D_{f} \rightarrow J_{\infty}\lbrack 1\rbrack\).

\section*{4. Determining the global class exactly}

\subsection*{4.1. The finite local class}

For a finite Galois extension \(E/F\) of nonarchimedean local fields
with group \(H\) of order \(d\), take \(T = R\Gamma(E,\mathbb{G}_{m})\).
We claim that \(b_{T}\) of (3) is the local fundamental class. The
triangle of \(T\lbrack 2\rbrack\) has first term
\(E^{\times}\lbrack 2\rbrack\) and third term \(D_{0}\). Equation (3)
completes the maps
\(b_{T}:{\mathbb{Z}} \rightarrow E^{\times}\lbrack 2\rbrack\) and
\(1_{D_{0}}\) to a morphism from the triangle of
\({\mathbb{Z}} \rightarrow {\mathbb{Q}} \rightarrow D_{0}\) to this
triangle. Apply degree-zero derived \(H\)-invariants. The middle
vertical map is
\[h:{\mathbb{Q}} \rightarrow H^{2}\left( F,\mathbb{G}_{m} \right) = {\mathbb{Q}}/{\mathbb{Z}}\]
by Galois descent. Restriction on Brauer groups multiplies invariants by
\(d\), so \(dh(x) = x\operatorname{mod}{\mathbb{Z}}\). The only solution
is \(h(x) = x/d\operatorname{mod}{\mathbb{Z}}\), since a divisible group
has no nonzero finite quotient. Thus \(b_{T}\) inflates to
\(h(1) = 1/d\). The relative Brauer group injects by Hilbert 90. This
proves the claim.

\subsection*{4.2. An auxiliary field and a single large decomposition
group}

Naturality for \(B_{f} \rightarrow D\) now gives
\(\operatorname{res}_{G_{w}}b_{D} = \operatorname{res}_{G_{w}}\alpha_{1}\)
at every finite \(w\) in \(S(L)\). These restrictions alone may fail to
separate classes. To fix this choose a cyclic extension
\(E/{\mathbb{Q}}\) of degree \(n\), for example a subfield of a prime
cyclotomic field of prime conductor congruent to 1 modulo \(n\). Put
\(M = LE\), \(r = \lbrack M:L\rbrack\). Choose a prime \(q\) unramified
in \(M\) with Frobenius generating
\(\operatorname{Gal}(E/{\mathbb{Q}})\). This is possible by Chebotarev.
Its decomposition group in \(M\) has order divisible by \(n\).

Choose \(S\) from the start to contain \(q\), infinity, the primes
ramifying in \(M\), those dividing \(2n|\mu(L)|\), and supports killing
the class groups of all intermediate fields of \(M/{\mathbb{Q}}\). These
conditions survive any further enlargement. Let \(b_{M}\) denote the
analogous class of \(D\) for \(M\), and \(a_{M}\) its global fundamental
class. Write \(b_{M} = ta_{M}\). The finite local calculation at \(q\)
implies \(t \equiv 1\operatorname{mod}n\) since the restriction of
\(a_{M}\) generates the group of order equal to the decomposition
degree. Thus \(rb_{M} = ra_{M}\).

Pullback from \(L\) to \(M\) acts by the idèle inclusion on \(H^{0}(D)\)
and by \(r\) on \(H^{2}(D)\), because the local degrees above any given
place sum to \(r\). By (3),
\[\inf b_{D} = rb_{M} = ra_{M} = \inf\alpha_{1}\text{ . }\quad(4)\]
Inflation here includes the coefficient map. The last equality is the
class formation inflation law (Kottwitz, proof of Lemma 8.3, p. 39). The
image of the generator has order \(n\) and so inflation is injective.
This proves \(b_{D} = \alpha_{1}\).

\section*{5. Adding the infinite local classes}

At a complex place \(w\) over the real place let \(H = G_{w}\) have
order 2. Take the two-stage object with triangle
\[L_{w}^{\times} \rightarrow B_{w}^{+} \rightarrow D_{0}\lbrack - 2\rbrack\overset{k_{w}}{\rightarrow}L_{w}^{\times}\lbrack 1\rbrack,\]
where \(k_{w}\) is given by (3) from the class of \(- 1\) in
\(H^{2}\left( H,{\mathbb{C}}^{\times} \right) = {\mathbb{R}}^{\times}/{\mathbb{R}}_{> 0}\).
Induce over the orbit and call the resulting complex \(B_{\infty}^{+}\).
Its lower term is \(J_{\infty}\). Its upper cohomology is
\(Y_{\infty} \otimes D_{0}\).

The maps \(J_{\infty} \rightarrow C\) and
\(Y_{\infty} \otimes D_{0}\overset{\operatorname{aug}}{\rightarrow}D_{0}\)
commute with the connecting arrows by (4) and the compatibility of the
local and global classes. Hence they extend to a map
\(B_{\infty}^{+} \rightarrow D\) by the triangle axiom. On
\(J_{\infty}\) this is the given map to \(D\). Put
\[B^{+} = B_{f} \oplus B_{\infty}^{+},\quad A^{+} = \operatorname{fib}\left( B^{+} \rightarrow D \right)\text{ . }\]
We regard the arrow as an object of the derived category of arrows. One
may take actual cochain maps after replacements, representing the
triangle morphism by a homotopy commutative square. Only this single
square and its cofiber are needed. The map on the lower term is
determined by \(H^{0}\) by orthogonality of the standard truncations.

\subsection*{5.1. Its integral extension class}

The cohomology arrows are \(\mathcal{J}\) and
\(\mathcal{X} \otimes D_{0}\) in degrees 0 and 2. Formula (3) holds in
the arrow category too. Indeed in the difference-of-compositions
sequence of §2 the sole further term to check is the surjectivity of
\[\operatorname{Ext}_{G}^{1}(Y \otimes {\mathbb{Q}},J) \rightarrow \operatorname{Ext}_{G}^{1}(Y \otimes {\mathbb{Q}},C)\text{ . }\]
It follows from
\(\operatorname{Ext}_{G}^{2}(Y \otimes {\mathbb{Q}},U) = 0\). Thus the
two-stage invariant of the arrow corresponds by (2) to \(\alpha\). The
derived fiber on arrows is an exact functor, and the two cohomology
arrows are surjections, also after tensoring \(\mathcal{X}\) with
\(D_{0}\). Applying the fiber to (3) therefore gives
\[U \rightarrow A^{+} \rightarrow \left( X \otimes D_{0} \right)\lbrack - 2\rbrack\overset{\alpha_{3}\lbrack - 1\rbrack \circ \delta_{X}\lbrack - 2\rbrack}{\rightarrow}U\lbrack 1\rbrack\text{ . }\quad(5)\]
The diagram inducing \(\delta_{X}\) stays exact on kernels because the
augmentation sequence is split over \(\mathbb{Z}\). We use the
suspension identifications of the exact fiber functor. Changing the
common connecting-arrow convention changes at most one integral sign.

The triangle (5) maps to the Tate triangle
\(U \rightarrow P_{S} \rightarrow X\lbrack - 1\rbrack\overset{\alpha_{3}\lbrack - 1\rbrack}{\rightarrow}U\lbrack 1\rbrack\)
by the identity on \(U\) and \(\delta_{X}\lbrack - 2\rbrack\) on the
quotient. The cone of the latter is rational. Consequently the map
becomes an isomorphism after every derived \(p\)-completion.

\section*{6. What must be identified at infinity}

Take the cofiber of \(J_{\infty} \rightarrow B_{\infty}^{+}\) and of
\(J_{\infty} \rightarrow D\). There results a map
\[\rho_{0}:\left( Y_{\infty} \otimes D_{0} \right)\lbrack - 2\rbrack \rightarrow D_{f}\text{ . }\]
Its degree-2 map is augmentation. Its composite with the boundary
\(D_{f} \rightarrow J_{\infty}\lbrack 1\rbrack\) equals the direct sum
of the local \(k_{w}\) under induction. Quotienting source and target of
\(B^{+} \rightarrow D\) by the same \(J_{\infty}\) preserves its fiber,
so
\[A^{+} \simeq \operatorname{fib}\left( B_{f} \oplus \left( Y_{\infty} \otimes D_{0} \right)\lbrack - 2\rbrack \rightarrow D_{f} \right)\text{ . }\quad(6)\]
All comparisons so far have been made before fixing \(p\).

\subsection*{6.1. Completion and cochain models}

For \(p \in S_{f}\) let
\({\hat{T}}_{p} = \operatorname{Rlim}_{a}\left( T \otimes^{\text{L }}{\mathbb{Z}}/p^{a} \right)\).
We use \(\operatorname{cone}\left( p^{a}:T \rightarrow T \right)\) with differential
\(\left( dx + p^{a}y, - dy \right)\) and transition
\((x,y) \mapsto (x,py)\). In particular \({\hat{D_{0}}}_{p}\), meaning
the completion of \(D_{0}\), is \({\mathbb{Z}}_{p}\lbrack 1\rbrack\) via
the torsion coordinates. Write \(R,R_{f},R_{\infty}\) for ordinary
continuous cochains of \(L\) globally with \(S\) allowed, at the finite
places in \(S(L)\), and at infinity, with coefficients
\({\mathbb{Z}}_{p}\). Add \((1)\) for the same complexes with the
cyclotomic twist. Let
\(K_{f}(1) = \operatorname{fib}\left( R(1) \rightarrow R_{f}(1) \right)\).

Kummer theory and étale to Galois comparison give, naturally for
localization,
\[{\hat{A}}_{p} \simeq R(1)\lbrack 1\rbrack,\quad{\hat{B}}_{f,p} \simeq R_{f}(1)\lbrack 1\rbrack,\quad{\hat{J}}_{\infty,p} \simeq R_{\infty}(1)\lbrack 1\rbrack\text{ . }\]
Indeed
\(\mathbb{G}_{m} \otimes^{\text{L }}{\mathbb{Z}}/p^{a} \simeq \mu_{p^{a}}\lbrack 1\rbrack\)
since \(p\) is inverted. Apply Milne II, Proposition 2.9 to the finite
sheaves and take inverse limits. The identifications with ordinary local
cochains include the action permuting the places. We have
\[T \coloneqq {\hat{D}}_{f,p} \simeq K_{f}(1)\lbrack 2\rbrack,\quad\lambda:T \rightarrow R_{\infty}(1)\lbrack 2\rbrack\text{ . }\]
In the coordinates \((x,b)\) of this shifted fiber the map
\(j:R_{f}(1)\lbrack 1\rbrack \rightarrow T\) is \((0,b)\), and
\(\lambda\) is restriction of \(x\) at infinity, up to the sign of the
boundary. Indeed in \(D\) the additional coordinate has differential
\(\operatorname{res}_{\infty}x - db_{\infty}\).

\textbf{The remaining map.} Put
\(Z = Y_{\infty} \otimes {\mathbb{Z}}_{p}\). Completion of (6) gives
\[{\mathbb{Z}}_{p} \otimes P_{S} \simeq \operatorname{fib}\left( R_{f}(1)\lbrack 1\rbrack \oplus Z\lbrack - 1\rbrack\overset{j + \rho}{\rightarrow}T \right),\quad\rho = {\hat{\rho}}_{0,p}\text{ . }\quad(7)\]
Here \(H^{1}(T) = {\mathbb{Z}}_{p}\) by the sum of invariants and
\(H^{1}(\rho)\) is augmentation.

\section*{7. The map furnished by duality}

The finite-place trace
\(\tau:T \rightarrow {\mathbb{Z}}_{p}\lbrack - 1\rbrack\) is obtained by
truncation onto \(H^{1}\). On \(j\) it is the sum of local invariants.
Write
\(D^{\ast} = \operatorname{RHom}_{{\mathbb{Z}}_{p}}\left( D,{\mathbb{Z}}_{p} \right)\)
as in §1. Global and local cup products give isomorphisms
\[\psi:T\overset{\sim}{\rightarrow}R^{\ast}\lbrack - 1\rbrack,\quad\varphi:R_{f}(1)\lbrack 1\rbrack\overset{\sim}{\rightarrow}R_{f}^{\ast}\lbrack - 1\rbrack,\]
\[\psi j = \left( \operatorname{res}_{f} \right)^{\ast}\lbrack - 1\rbrack\varphi\text{ . }\quad(8)\]
The label on each arrow denotes an isomorphism. We specify the signs
explicitly below. These statements use only the finite-place compact
condition over the totally imaginary field \(L\). In modified duality
the complex terms at infinity vanish. At finite level this is
Artin--Verdier duality (Milne II, Corollary 3.3) and local duality
(Milne I, §2). The trace comes from the Brauer sum by the Kummer
sequence. The isomorphisms over \({\mathbb{Z}}_{p}\) follow by reduction
modulo \(p\) and derived Nakayama. All underlying complexes have bounded
finitely generated cohomology by finiteness, the finite-level exact
sequences and completeness. A quasi-isomorphism on the underlying
complexes suffices, since the pairings themselves are equivariant.

\subsection*{7.1. Keeping the module action}

Use the left action of the global cochain algebra \(R\) on \(T\). For
\(r\) of degree \(i\),
\[r \cdot (x,b) = \left( r\operatorname{\smile}x{,( - 1)}^{i}\operatorname{res}_{f}r\operatorname{\smile}b \right)\text{ . }\]
The adjoint of \(\tau\) composed with this action sends \(t\) to the
functional on \(r\) with value \(( - 1)^{|t|i}\tau(r \cdot t)\). This
defines \(\psi\). Use the transposed right multiplication action on
\(R^{\ast}\), including the Koszul interchange. Associativity makes
\(\psi\) a map of left modules. Restricting to \(j\) gives \(\varphi\)
by precisely the same rule. Both \(\lambda\) and the transpose of
restriction at infinity respect the corresponding action. In particular
all these maps commute with the action in group hypercohomology.

Since the infinite completions are complex, \(R_{\infty}\) has only
\(H^{0} = Z\). Use the dual basis of places to identify
\(R_{\infty}^{\ast}\lbrack - 1\rbrack\) with \(Z\lbrack - 1\rbrack\).
Define
\[s = \psi^{- 1} \circ \left( \operatorname{res}_{\infty} \right)^{\ast}\lbrack - 1\rbrack:Z\lbrack - 1\rbrack \rightarrow T\text{ . }\quad(9)\]
Evaluation on the constant 1 shows that \(H^{1}(s)\) is augmentation. It
is essential to prove \(s = \rho\) in the equivariant derived category.
For odd \(p\) this already follows by Shapiro and exactness of
invariants for the stabilizers of order two. We give the argument at 2
next.

\section*{8. Separating the real places at 2}

Fix \(p = 2\) and a stabilizer \(H = G_{w}\) of order two. Let \(u\)
generate \(H^{2}\left( H,{\mathbb{Z}}_{2} \right)\) and let
\(\mathbb{H}^{i}(H, - )\) denote group hypercohomology. We use only
positive powers of \(u\).

\subsection*{8.1. Detection of maps out of one orbit}

By Shapiro a morphism \(Z\lbrack - 1\rbrack \rightarrow T\) is
determined by its component at \(w\) in \(\mathbb{H}^{1}(H,T)\). Suppose
this component has zero ordinary \(H^{1}\) and kills \(u^{a}\) in the
induced map on hypercohomology from
\({\mathbb{Z}}_{2}\lbrack - 1\rbrack\) for a sufficiently large \(a\).
Then it vanishes.

Indeed the component lifts to
\(\mathbb{H}^{1}\left( H,\tau_{\leq 0}T \right)\), since
\(H^{1}(T) = {\mathbb{Z}}_{2}\) and \(H^{> 1}(T) = 0\). For any bounded
complex in degrees at most zero, multiplication by \(u^{a}\) is an
isomorphism from degree 1 to degree \(2a + 1\). For a module this is the
two-periodic resolution, and in general it follows by truncation, or by
comparison with Tate hypercohomology in positive degrees. The map
\[\mathbb{H}^{2a + 1}\left( H,\tau_{\leq 0}T \right) \rightarrow \mathbb{H}^{2a + 1}(H,T)\]
is injective because the preceding term is
\(H^{2a - 1}\left( H,{\mathbb{Z}}_{2} \right) = 0\). This gives the
assertion.

\subsection*{8.2. High-degree localization, including its dual}

Let \(F = L^{H}\). In all sufficiently large degrees the following maps
induce isomorphisms on \(H\)-hypercohomology.
\[R \rightarrow R_{\infty},\quad R(1) \rightarrow R_{\infty}(1),\quad\lambda:T \rightarrow R_{\infty}(1)\lbrack 2\rbrack\text{ . }\]
Indeed Hochschild--Serre and Shapiro identify the first two with
localization over \(F\). At finite level restriction to the real places
is an isomorphism in degrees at least 3 by Poitou--Tate (Milne I,
Theorem 4.10(c)). Finite-place cohomology vanishes there. The inverse
systems in each fixed degree consist of finite groups and have vanishing
derived inverse limit in degree one. This proves the assertion for the
integral coefficients, and the fiber triangle gives it for \(\lambda\).
The chosen sets contain all places above 2, and the extension used in
descent is unramified outside the chosen set.

The dual map \(R_{\infty}^{\ast} \rightarrow R^{\ast}\) has the same
property. We include the proof since dualizing after passage to ordinary
invariants would not justify it.

\section*{8.3. Perfect cones and the diagonal action}

Let \(D\prime\) be the cone of \(R \rightarrow R_{\infty}\) over
\({\mathbb{Z}}_{2}\lbrack H\rbrack\). Resolve it by a bounded-above
complex of finite free modules. Far to the left, replace the tail by its
top cokernel \(N\), embedded into the next free module since that degree
is exact. Thus \(N\) is a finite free \({\mathbb{Z}}_{2}\)-module. The
remaining free terms have zero positive group cohomology, so
\(H^{j}(H,N) = 0\) for large \(j\) and hence for all \(j > 0\) by
periodicity. In particular \(H^{1}(H,N/2) = 0\). Over
\({\mathbb{F}}_{2}\lbrack H\rbrack\) this excludes every Jordan block of
length one. All remaining blocks have length two. Lifting a free basis
modulo 2 now gives a surjection from a free
\({\mathbb{Z}}_{2}\lbrack H\rbrack\)-module of the same
\({\mathbb{Z}}_{2}\)-rank, hence an isomorphism. Thus \(D\prime\) and
its contragredient dual are perfect, proving the dual assertion.

Write \(\mathcal{W} = S_{\infty}(L)^{H}\). These fixed places correspond
to the real places of \(F\). In degree \(2a + 1\) for large \(a\), the
source and target of
\[\lambda s:R_{\infty}^{\ast}\lbrack - 1\rbrack \rightarrow R_{\infty}(1)\lbrack 2\rbrack\]
have one copy of \({\mathbb{F}}_{2}\) per \(w\prime \in \mathcal{W}\),
coming respectively from \(H^{2a}\left( H,{\mathbb{Z}}_{2} \right)\) and
\(H^{2a + 3}\left( H,{\mathbb{Z}}_{2}(1) \right)\). Free orbits
contribute zero. This map is invertible by §8.2 and (8).

For each \(w\prime\) lift the vector with coordinate \(u^{b}\) at
\(w\prime\) and zero elsewhere to \(\mathbb{H}^{2b}(H,R)\) for some
large \(b\). Its action on both ends is the projection to \(w\prime\)
followed by periodicity. Indeed the constants in \(R_{\infty}\) give an
equivariant quasi-isomorphism of algebras from the product of the copies
of \({\mathbb{Z}}_{2}\). Its transposed multiplication acts on the dual
basis by the same coordinate projections. By §7.1 the map commutes with
this action. Applied to an input in a different coordinate the action
kills the input, hence the \(w\prime\) output must vanish by
periodicity. Thus the matrix is diagonal. Every diagonal entry is 1.

This step is needed even if complex conjugation is central. In that case
the entire orbit can consist of fixed places. Invertibility alone would
allow mixing them.

\section*{8.4. Testing the integral map at a fixed place}

By construction \(\lambda\rho\) is the completed boundary of the induced
infinite-place triangle of §5, up to a common sign. It is a direct sum
over places. At a fixed place its component, after shifting the source
to degree zero, is a class in
\[H^{3}\left( H,{\mathbb{Z}}_{2}(1) \right) = {\mathbb{Z}}/2\text{ . }\]
To see that it is nonzero, reduce modulo 2. The dimension shift
\(\delta\) is an isomorphism after derived reduction since the rational
term disappears. For the remaining class \(b_{w}\) the map
\[H^{2}\left( H,{\mathbb{C}}^{\times} \right) \rightarrow H^{3}\left( H,\mu_{2} \right)\]
is the Kummer boundary, since
\({\mathbb{C}}^{\times} \otimes^{\text{L }}{\mathbb{F}}_{2} \simeq \mu_{2}\lbrack 1\rbrack\).
Its kernel is twice \(H^{2}\left( H,{\mathbb{C}}^{\times} \right)\),
which is zero. Thus the image of the class of \(- 1\) is nonzero.
Consequently the integral map is nonzero, and multiplication by
\(u^{a}\) on that class remains nonzero. This holds at each fixed place.
With the coordinate bases of §8.3 the induced matrix in high degrees is
the identity.

\textbf{Conclusion at 2.} The maps \(\lambda\rho\) and \(\lambda s\)
coincide in all sufficiently high odd degrees of \(H\)-hypercohomology.
As \(\lambda\) is an isomorphism there, \(\rho - s\) kills the class
\(u^{a}\) inserted in the \(w\) coordinate. Its ordinary degree-1 map is
zero by augmentation. Section 8.1 and Shapiro imply \(\rho = s\).

\subsection*{8.5. The resulting object}

Use this equality in (7) for every \(p\). Combining (8) and (9) gives
\[{\mathbb{Z}}_{p} \otimes P_{S} \simeq \operatorname{fib}\left( \left( R_{f}^{\ast} \oplus R_{\infty}^{\ast} \right)\lbrack - 1\rbrack \rightarrow R^{\ast}\lbrack - 1\rbrack \right) \simeq K^{\ast}\lbrack - 2\rbrack\text{ . }\quad(10)\]
Here \(K\) uses ordinary infinite cochains, even at 2. The use of
modified support in §7 only established the intermediate isomorphism
\(\psi\) with the finite-place condition over the totally imaginary
field. The passage to ordinary support in (10) was proved separately.

There is a choice of homotopy in realizing equality of the infinite
summands. The next section fixes the finite square strictly and shows
why that choice has no effect on the two cohomological identifications.
This matters when a global class has locally trivial image.

\section*{9. The cochain signs on the unit group}

Use cochain models with simultaneous restriction maps and associative
cup product. For instance use continuous cochains over the base with
coefficients in functions on the finite set of sheets, pointwise
multiplication and its twisted module, and the local pullbacks of these
coefficients. The commuting deck transformations give the group action.
This model computes the preceding restrictions by Shapiro, compatibly
with cup products. The cochains are torsion free over
\({\mathbb{Z}}_{p}\) and hence flat. One may also take flat replacements
for tensor products.

Represent \(\tau\) by a map into a bounded-below injective resolution
\(I\prime\) of \({\mathbb{Z}}_{p}\lbrack - 1\rbrack\) over
\({\mathbb{Z}}_{p}\lbrack G\rbrack\). Its terms are injective over
\({\mathbb{Z}}_{p}\) by the induction adjunction. Compute \(\psi\) by
§7.1 and define the local map \(\varphi\) using \(\tau j\). The finite
square (8) then commutes on cochains. On the infinite summand take a
resolution and choose a homotopy witnessing (9) with \(\rho\) in place
of \(s\). Such a homotopy exists after the replacements by equality in
the derived category. Use zero homotopy on the finite summand. In the
map on fibers only the infinite input can contribute a correction to the
second component.

\subsection*{9.1. A formula for the dual fiber}

Put \(R_{\text{loc}} = R_{f} \oplus R_{\infty}\). For a degree-\(n\)
pair \((a,b)\) in the fiber of restriction transposed from
\(\operatorname{Hom}\left( R_{\text{loc}},I\prime \right)\) to
\(\operatorname{Hom}(R,I\prime)\), use the following functional on \(K\)
with values in \(I\prime\lbrack - 1\rbrack\).
\[(r,h) \mapsto b(r){+ ( - 1)}^{n + 1}a(h)\text{ . }\quad(11)\] Here
\(a\) has degree \(n\), \(b\) degree \(n - 1\). This is an isomorphism
of complexes. In fact the second component of the fiber differential is
\(a\operatorname{res} - db\) with \(db\) the Hom differential. On the
functional side the contribution of \(\operatorname{res}r\) is
\({- ( - 1)}^{n}( - 1)^{n + 1}a\left( \operatorname{res}r \right) = a\left( \operatorname{res}r \right)\),
and the two remaining differentials have the displayed shifts.

The finite subfiber in (7) is \(R(1)\lbrack 1\rbrack\) via
\[x \mapsto \left( \operatorname{res}_{f}x,0,(x,0) \right)\text{ . }\]
This is the canonical map from the first term of the completed
localization triangle, as seen by projection to \(x\) and cancellation
of the identical finite terms. Before completion it induces the identity
on \(U\). Its infinite input is zero.

\section*{9.2. Comparing the two markings}

For \(x\) in degree \(n\) of \(R(1)\lbrack 1\rbrack\) and \((r,h)\) in
degree \(i\) of \(K\), (11) gives
\[( - 1)^{(n + 1)i}\tau(r\operatorname{\smile}x,h_{f}\operatorname{\smile}\operatorname{res}_{f}x)\text{ . }\quad(12)\]
The global sign is \(( - 1)^{(n - 1)i}\). The local sign has exponent
\(n + 1 + (n + 1)(i - 1)\), the same parity. For \(n = 0,i = 2\) this is
exactly the compact-first cup pairing. The map \(K \rightarrow K_{f}\)
forgetting infinity is an isomorphism in degree 2 since the infinite
terms have only degree zero. Under Kummer comparison the global class of
\(v \in U\) is positive. In the reduction cone subtract the differential
of \((0,c)\) with \(p^{a}c = v\) in additive notation, leaving
\((0,dc)\). Equivalently this is the torsor of roots with cocycle
\(gc - c\). This calculation works on a cover where a root exists. No
injectivity of localization on completed units has been assumed.

For \(n = 1\) a local constant \(h\) enters (11) with positive sign. The
finite functional is the local invariant by (8), and the infinite
functional is the dual coordinate by (9). The projection from (6) on
degree 1 after completion identifies that group with
\(X_{p} \subset Y_{p}\) via the torsion coordinates of the Brauer terms.
Indeed the lower cohomology of the three objects contributes only in
degrees at most zero, and (5) identifies the projection of the upper
terms with the kernel of augmentation. Moreover
\(H^{1}(K) = Y_{p}/{\mathbb{Z}}_{p}\text{ diag}\) because a character
into \({\mathbb{Z}}_{p}\) trivial at the specified places factors
through a finite class group.

\subsection*{9.3. Fixing the remaining integral sign}

Use cofibers with differential \((db + fa, - da)\) and boundary the
projection to the shifted source. Represent \(\delta\) by
\(D_{0} \leftarrow \operatorname{cone}({\mathbb{Z}} \rightarrow {\mathbb{Q}}) \rightarrow {\mathbb{Z}}\lbrack 1\rbrack\).
In the reduction cone of §6.1 for \(m = p^{a}\), the pair \(( - 1,1/m)\)
is a cycle in degree \(- 1\). It maps to the torsion coordinate \(1/m\)
on the left and \(- 1\) on the right. Thus the arrow from (5) to the
Tate triangle sends the torsion coordinates to their negatives on
\(X_{p}\) with this convention. The shift by two does not alter it. This
is one sign over \(\mathbb{Z}\), uniform in \(S\) and \(p\).

\section*{9.4. A fixed rational comparison for the dual}

Let
\(C_{S} = \operatorname{RHom}_{\mathbb{Z}}\left( P_{S},{\mathbb{Z}} \right)\lbrack - 1\rbrack\),
the contragredient dual shifted by \(- 1\), and put
\(\Lambda = {\mathbb{Z}}\lbrack G\rbrack\). Its Euler characteristic is
\[\chi_{\Lambda}\left( C_{S} \right) = - \Omega_{3}(L/{\mathbb{Q}})^{\vee}\text{ . }\quad(13)\]
By dualizing (10) and shifting we obtain an integral isomorphism
\[K\lbrack 1\rbrack\overset{\sim}{\rightarrow}{\mathbb{Z}}_{p} \otimes C_{S}\text{ . }\quad(14)\]
The evaluation pairing on \(K^{i}\) and its degree \(2 - i\) functional
has interchange sign \(( - 1)^{i(2 - i)}{= ( - 1)}^{i}\), since the
total shift by two is even. Consequently the minus on \(X_{p}\) in §9.3
cancels in (14), and the unit pairing is unchanged. Here \(P_{S}\) is
taken with connecting arrow \(\alpha_{3}\lbrack - 1\rbrack\) as in §5.
If the convention for representing a Yoneda extension by that arrow is
reversed, negate the integral \(X\) identification once. The underlying
complex is unchanged up to isomorphism.

Under the rational markings in (14), \(H^{0}\left( C_{S} \right)\) is
the dual of \(X\) and \(H^{1}\left( C_{S} \right)\) is the dual of \(U\)
after tensoring with the relevant field. More explicitly the class of
local constants goes to the functional on \(X\) defined by coordinates,
and the compact class of degree two goes to the functional on \(U\) of
(12). This proves the comparison theorem with its allowed integral
marking. Torsion in the cohomology of the dual has not been removed in
(14).

\subsection*{9.5. What has been used}

The argument up to (14) uses class formations, the computation of the
cohomology of the multiplicative group, and classical duality. In
particular it does not presume the marked version of the isomorphism
around Burns--Flach (1998), equation (69). The high-degree calculation
works for each order-two stabilizer even when the group order is
arbitrarily divisible by 2. The formula on the global cochains avoids a
possible dependence on Leopoldt's conjecture.

The remainder of the proof is conditional on the two external assertions
in §10. It uses the integral isomorphism (14) only with its rational
cohomology markings. It does not need a distinguished integral lift of a
basis of either rational cohomology group.

\section*{10. The weight-zero input}

Keep \(L/{\mathbb{Q}}\) totally imaginary and Galois. Let
\(E/{\mathbb{Q}}\) be a finite Galois splitting field for \(G\). For an
irreducible \(E\lbrack G\rbrack\)-module \(V\), a chosen embedding
\(\sigma_{0}:L \rightarrow {\mathbb{C}}\) and its conjugation \(c\), put
\[I = V^{G},\quad B = V^{c},\quad U(V) = \operatorname{Hom}_{E\lbrack G\rbrack}\left( V,E \otimes_{\mathbb{Z}}{\mathcal{O}}_{L}^{\times} \right)\text{ . }\]
For a vector space \(M\) let \(\lbrack M\rbrack\) denote its top
exterior power in degree \(\dim M\). Use the graded commutativity rule
throughout. The line and real comparison are
\[\mathcal{D}(V) = \lbrack I\rbrack^{- 1}\lbrack B\rbrack\left\lbrack {U(V)}^{\vee} \right\rbrack^{- 1},\quad I\overset{- i}{\rightarrow}B\overset{- R_{V}^{t}}{\rightarrow}{U(V)}^{\vee}\text{ . }\]
The second expression denotes the exact complex in degrees \(- 1,0,1\)
whose contraction gives \(\rho_{\infty}\). Here \(i\) is inclusion and
\(R_{V}(u)(v) = \log|\sigma_{0}\left( u(v) \right)|\) with the logarithm
taken on units before scalar extension. There is a single real
coordinate over \(\mathbb{Q}\).

Set \(T = S_{f} \cup \left\{ p \right\}\) and
\(S\prime = T \cup \left\{ \infty \right\}\). Let \(K_{p,T}\) be the
ordinary compact fiber over \(\mathbb{Q}\) for the regular coefficient
\(\Lambda_{p} = {\mathbb{Z}}_{p}\lbrack G\rbrack\) with left Galois
multiplication and right ring action. Write \(\rho_{\lambda,T}\) for the
comparison in XV.A, Proposition 2.2, specified in §§11--12.

\textbf{A1. Signed rationality.} There is \(z_{V} \in \mathcal{D}(V)\)
giving \(L^{\ast}\left( V_{a},0 \right)\) under the real comparison for
every embedding \(a:E \rightarrow {\mathbb{C}}\), with all finite Euler
factors included. For every \(\lambda \mid p\), the image
\(\rho_{\lambda,T}\left( z_{V} \right)\) generates the integral
determinant for every stable lattice in \(V_{\lambda}\).

\textbf{A2. Simultaneous bases.} For each \(p\) there is one integral
basis of
\(\det\limits_{\Lambda_{p}}\left( K_{p,T}\lbrack 1\rbrack \right)\)
specializing to \(\rho_{\lambda,T}\left( z_{V} \right)\) for all
\(V,\lambda \mid p\). A basis means an isomorphism from the unit object
in the determinant category. Specialization tensors on the right with
the left module \(V_{\lambda}\).

These are the parts used of XV.A, Theorems 1.1 and 1.2. The determinant
convention for regular coefficients is that of XV, §6 and Definition
11.1. Individual integrality would only control maximal orders. The
simultaneous assertion is needed at primes dividing \(|G|\).

\section*{11. Transport of the rational coordinates}

For a left \(G\)-module \(M\) put \(T_{V}(M){= (V \otimes M)}^{G}\),
extending scalars as needed. Turn \(M\) into a right module by
inversion. The change of coordinates over a field of characteristic zero
is
\[M_{\text{right }} \otimes_{E\lbrack G\rbrack}V \rightarrow T_{V}(M),\quad m \otimes v \mapsto \sum_{g \in G}gv \otimes gm\text{ . }\quad(15)\]
Shapiro gives \(K_{p,T} \simeq K\) for \(L,S\prime\) integrally with
this right action. To check (15), realize the regular coefficient with
basis \(\lbrack g\rbrack\). On restriction to \(L\) the coefficient at
\(\lbrack 1\rbrack\) is the Shapiro component \(m\). Invariance then
makes the coefficient at \(\lbrack g\rbrack\) equal to \(gm\). Right
multiplication by \(h\) replaces the first coefficient by \(h^{- 1}m\),
and evaluation \(\lbrack g\rbrack \mapsto gv\) gives (15). The
calculation applies to whole orbits of local terms and hence to the
fiber.

On \(X^{\vee}\) take the local constants in these invariant coordinates.
Identify \(T_{V}\left( U^{\vee} \right)\) with \(U_{S}(V)^{\vee}\) by
contraction divided by \(n = |G|\), where
\(U_{S}(V) = \operatorname{Hom}_{E\lbrack G\rbrack}\left( V,E \otimes_{\mathbb{Z}}U \right)\).
Indeed the opposite Kummer class restricts to the tensor specified by
\(u \in U_{S}(V)\), while the compact trace after restriction is
multiplied by \(n\) by the sum of local degrees. Formula (12) gives this
very contraction. These choices are rational, including at primes
dividing \(n\). They specify the cohomology coordinates of the
determinant of \(T_{V}\left( C_{S} \right)\).

\subsection*{11.1. Two exact sequences}

Choose a place \(w\) above each \(q \in S_{f}\). Write
\(G_{q},I_{q},e_{q},f_{q}\) for its decomposition group, inertia group,
ramification index and residue degree. Put \(A_{q} = V^{I_{q}}\),
\(F_{q} = V^{G_{q}}\), \(F_{S} = \bigoplus_{q \in S_{f}}F_{q}\),
\(X\prime_{S}(V) = T_{V}\left( X^{\vee} \right)\). We use
\[0 \rightarrow I\overset{- \operatorname{diag}}{\rightarrow}B \oplus F_{S} \rightarrow X\prime_{S}(V) \rightarrow 0,\quad(16)\]
\[0 \rightarrow F_{S}\overset{k}{\rightarrow}U_{S}(V)^{\vee} \rightarrow {U(V)}^{\vee} \rightarrow 0,\quad(17)\]
\[k_{q}(v)(u) = e_{q}^{- 1}\operatorname{ord}_{w}\left( u(v) \right)\text{ . }\]
The first is the dual of augmentation in orbit coordinates. The second
is the dual of the valuation sequence on applying
\(\operatorname{Hom}_{G}(V, - )\), with each dual orbit identified by
evaluation at \(w\) and scaled by \(1/e_{q}\). The finite class group
disappears rationally.

\section*{11.2. The local factor at every finite prime}

For \(v \in F_{q}\) the positive degree-one local insertion in XV.A is
represented by \(v\) times the unramified additive character taking the
value 1 on arithmetic Frobenius. When \(q \neq p\) the parameter is
minus its value on geometric Frobenius. At \(q = p\) the negative
Bloch--Kato connecting map has the same normalization, by solving
\((1 - \varphi)x = 1\) in the completed maximal unramified extension and
using \(g \mapsto x - gx\).

Pair this character with the positive Kummer class, compact argument
first. For a local element \(a\), the value of the invariant is
\(\operatorname{ord}(a)\) with the normalized valuation. One check
modulo \(m = p^{b}\) is to lift the character to integer values
\(\overset{\sim}{u}\) and take an \(m\)-th root \(z\) of \(a\). The
coboundary of \(g \mapsto z^{\overset{\sim}{u}(g)}\) is the Kummer-first
product times the cyclic algebra cocycle \(a^{d\overset{\sim}{u}/m}\).
The latter has invariant \(\operatorname{ord}(a)/m\). Switching the two
classes negates the first product, giving the asserted positive sign.

On passing to \(L_{w}\) the unramified character acquires the factor
\(f_{q}\) and restriction multiplies the invariant by \(e_{q}f_{q}\).
Thus the evaluation on \(u \in U_{S}(V)\) is
\[\frac{f_{q}\operatorname{ord}_{w}\left( u(v) \right)}{e_{q}f_{q}} = k_{q}(v)(u)\text{ . }\quad(18)\]
Equivalently each of the \(n/|G_{q}|\) points of the orbit contributes
equally in (15). Dividing by \(n\) in the pairing and multiplying by
\(f_{q}\) reproduces (18). The scalar belongs to the rational change of
coordinates. No integral comparison has inverted \(e_{q}\).

\subsection*{11.3. The crystalline condition}

For \(q = p\) trivialize \(V_{\lambda}\) over a finite local Galois
extension \(D/{\mathbb{Q}}_{p}\), with maximal unramified subfield
\(D_{0}\prime\). The crystalline period space at weight zero is
\[\left( D_{0}\prime \otimes_{{\mathbb{Q}}_{p}}V_{\lambda} \right)^{\operatorname{Gal}}\left( D/{\mathbb{Q}}_{p} \right)\text{ . }\]
After extending scalars to split \(D_{0}\prime\), projection to one
embedding identifies it with the inertia invariants. Arithmetic
Frobenius on the first factor becomes inverse arithmetic Frobenius on
the coefficient. Both terms of the local complex use this same
projection, preserving its identity volume. The tangent quotient
vanishes at weight zero. This also identifies the fixed directions in
(18) when the extension is ramified at \(p\).

\section*{12. One comparison defined over the splitting field}

Let \(\varphi_{q}\) be geometric Frobenius on \(A_{q}\) and
\(B_{q} = \operatorname{im}\left( 1 - \varphi_{q} \right)\). Finite
order gives \(A_{q} = F_{q} \oplus B_{q}\). Fix an order on the finite
primes. Form the complex in degrees \(- 1,0,1\)
\[I\overset{- \operatorname{diag}}{\rightarrow}B \oplus \bigoplus_{q}A_{q}\overset{0 \oplus \left( 1 - \varphi_{q} \right)_{q}}{\rightarrow}\left( \bigoplus_{q}A_{q} \right) \oplus {U(V)}^{\vee}\text{ . }\quad(19)\]
The last component of the second arrow is zero. Its cohomology in degree
zero is \(X\prime_{S}(V)\) by (16), and in degree one it is
\(F_{S} \oplus {U(V)}^{\vee}\), identified with \(U_{S}(V)^{\vee}\) by
any splitting of (17). A change of splitting is unipotent.

Give each pair
\(\left\lbrack A_{q} \right\rbrack\left\lbrack A_{q} \right\rbrack^{- 1}\)
its identity volume in the same basis. Use the factorization of the
determinant into the local subcomplex and the shifted quotient. Order
the finite pairs first, then
\(\lbrack B\rbrack\lbrack I\rbrack^{- 1}\left\lbrack {U(V)}^{\vee} \right\rbrack^{- 1}\).
Move \(\lbrack I\rbrack^{- 1}\) in front of \(\lbrack B\rbrack\) by
graded symmetry. By the cohomology isomorphism this defines
\[J_{S,V}:\mathcal{D}(V) \rightarrow \left\lbrack X\prime_{S}(V) \right\rbrack\left\lbrack U_{S}(V)^{\vee} \right\rbrack^{- 1} = \det T_{V}\left( C_{S} \right)\text{ . }\quad(20)\]
In particular the contraction on \(B_{q}\) is
\(\det(1 - \varphi_{q} \mid B_{q})\) and the two fixed pieces are
retained. This construction makes sense also for a singular Euler
factor.

\textbf{Comparison lemma.} Under (14) and (15) the comparison
\(\rho_{\lambda,T}\) at every \(\lambda \mid p\) is the scalar extension
of \(J_{S\prime,V}\).

\textbf{Proof.} In XV.A, Proposition 2.2 the filled complex at weight
zero has cohomology \(I\) and \({U(V)}^{\vee}\) in degrees 0 and 2,
after extending coefficients. Over a field it can be replaced by its
cohomology, and its map to the local conditions is determined in equal
degrees. The cone with local terms first has the negative diagonal on
constants and positive insertion from the local terms. Its projection on
compact degree two modulo insertions is precisely the compact-first
evaluation on global units by (12). Its local kernels and cokernels have
the coordinates (16) and (18). The pair at \(p\) agrees by §11.3. Thus
(19), including the determinant order just specified, gives the
comparison. Any residual choice of lift in degree one is the unipotent
change already noted. \ensuremath{\square}

\section*{13. Returning to the fixed set of places}

Write \(b_{V} = J_{S,V}\left( z_{V} \right)\), considered in the
determinant of \(T_{V}\left( C_{S} \right)\) via the rational
coordinates of §11. At every \(p \in S_{f}\), including all primes
dividing \(2n\), (14), A2 and the comparison lemma show that the family
\(\left( b_{V} \right)_{V}\) is the specialization of one
\(\Lambda_{p}\)-basis of the determinant of \(C_{S}\). Here and below we
use inversion for the switch to right modules.

\subsection*{13.1. Primes outside the set}

For \(p \notin S_{f}\) we have \(p\) prime to \(n|\mu(L)|\), and \(L\)
unramified at \(p\). Let \(Y_{\left\{ p \right\}}\) be the permutation
lattice on the places over \(p\). The maps on the two groups for \(S\)
and \(S\prime\) give exact sequences
\[0 \rightarrow X_{S} \rightarrow X_{S\prime} \rightarrow Y_{\left\{ p \right\}} \rightarrow 0,\]
\[0 \rightarrow U_{S} \rightarrow U_{S\prime} \rightarrow Y_{\left\{ p \right\}} \rightarrow 0\text{ . }\]
Here \(X_{S} = X\), \(U_{S} = U\). Surjectivity in the first follows by
adjusting a coordinate in \(S\), and in the second by the vanishing of
the \(S\)-class group. Over \({\mathbb{Z}}_{p}\) the terms are torsion
free. The dual complexes have just the corresponding dual cohomology,
and invariants are exact by averaging.

Choose a stable lattice in \(V_{\lambda}\). Its specialization uses the
norm in (15) and the divided contraction, both integral identifications
because \(n\) is a unit. Orbit evaluation has integral inverse given by
translation over the orbit. In the new local pair, averaging over the
order of \(\varphi_{p}\) splits off its fixed lattice. On the
complementary lattice \(1 - \varphi_{p}\) is invertible. If \(m\) is the
order,
\(\left( 1 - \varphi_{p} \right)\sum_{j = 0}^{m - 1}j\varphi_{p}^{j}\)
acts as \(- m\) there. The fixed valuation block has \(e_{p} = 1\). Thus
(16)--(20) identify the determinants for the two sets up to units, by
cancelling the two added orbit lattices. A1 for \(S\prime\) implies that
\(b_{V}\) is an integral component basis for \(S\).

Since \(p\) does not divide \(n\), \(\Lambda_{p}\) is maximal. Indeed
its regular trace pairing has determinant a unit, which precludes a
larger order. Over a maximal order the reduced norms of units comprise
all central units. The next step checks the necessary compatibility of
these components.

\section*{13.2. Rationality and the finite idèle}

Put \(A_{0} = {\mathbb{Q}}\lbrack G\rbrack\) and choose a determinant
basis \(b^{0}\) of \(C_{S}\) over \(A_{0}\). It exists since the
rational Euler characteristic vanishes by the unit theorem. It can be
obtained by identifying the even and odd parts of a rational projective
model. Denote the specialized bases by \(b_{V}^{0}\). Then
\[t_{V} = b_{V}/b_{V}^{0},\quad t{= \left( t_{V} \right)}_{V} \in {\text{ Z}\left( A_{0} \right)}^{\times}\text{ . }\quad(21)\]
Indeed the lines and maps in (15)--(20) commute with change of
representation and conjugation of coefficients. A1 for all embeddings
characterizes \(z_{V}\) uniquely and gives the same compatibility.
Taking ratios removes the choice of realization of each representation.
This is exactly Galois descent on the split center.

For \(p \notin S_{f}\), choose a local reference basis of the
determinant over \(\Lambda_{p}\). This exists since the rational class
vanishes and the order is maximal. The ratios of the \(b_{V}\) to that
basis are compatible by (21) and are units by §13.1. They therefore come
from a central unit of the maximal order. Act on the reference basis
with a reduced norm preimage. This proves simultaneous realizability at
the remaining primes.

\subsection*{13.3. Reading the locally free class}

Use the finite idèle description with \(\mathcal{J}\) the finite idèles
of the center.
\[\operatorname{Cl}(\Lambda) \simeq \mathcal{J}/\left( \operatorname{nr}\left( K_{1}\left( A_{0} \right) \right) \cdot \prod_{p}\operatorname{nr}\left( \Lambda_{p}^{\times} \right) \right)\text{ . }\quad(22)\]
See Burns--Flach (2003), diagram (32). The transitions from \(b^{0}\) to
the local integral bases represent the Euler class, up to taking the
inverse if transitions are reversed. To see this, stabilize the even and
odd sums of a perfect model and compare the rational identification with
each local one. Their composite is the automorphism in the relative
triple. Its reduced norms are the determinants of the specialized
transitions. Changing the integral identification gives exactly the
local norm ambiguity in (22).

Thus the class is the image of the diagonal finite idèle \((t)_{p}\), up
to negation and the involution \(\sharp\) on components
\(V \mapsto V^{\vee}\) if converting right to left. These ambiguities
will fix the resulting root number class. The element in (21) need not
be a rational reduced norm. Real signs at symplectic characters control
this last distinction.

\section*{14. Real orientations and the extended boundary}

Let \(V\) be an irreducible symplectic complex representation. Equip it
with an equivariant antilinear operator \(j\) satisfying
\(j^{2} = - 1\). For a real module \(M\), \(T_{V}(M)\) inherits this
structure. On a Hom space with source \(V\) use
\(u \mapsto |(u \circ j^{- 1})\), conjugating the target, and use the
induced structure on duals. Evaluation into the double dual and real
linear maps commute with these structures.

The ordered basis \(\left( v_{1},jv_{1},\ldots,v_{d},jv_{d} \right)\)
determines a positive half-line in the top complex exterior power, and
the reciprocal one in its inverse. It is independent of quaternionic
basis since the complex determinant is real and nonzero on the connected
group \(\operatorname{GL}_{d}\left( \mathbb{H} \right)\). The dimensions
are even. Graded permutations, signs on whole spaces and the natural
determinant isomorphisms of exact sequences preserve the positive rays,
as one sees by choosing compatible quaternionic bases.

In particular \(b_{V}^{0}\) is positive by the rational even-to-odd
identification. The real comparison in §10 is positive, as the
logarithmic map starts on a real module. The same holds for (15)--(20),
since the local linear maps are real or induced by elements of the
group, and one may use compatible splittings. It follows that
\[\operatorname{sgn}\left( t_{V} \right) = \operatorname{sgn}\left( L^{\ast}(V,0) \right) = \operatorname{sgn}\left( \zeta_{S,V}^{\ast}(0) \right)\text{ . }\quad(23)\]
Here \(\zeta_{S}\) denotes the equivariant function omitting the places
in \(S\). Indeed on removing the factor at \(q\) the multiplier on the
leading coefficient is
\[\left( \log q \right)^{\dim F_{q}}\det(1 - \varphi_{q} \mid B_{q}) > 0\text{ . }\]
The nonreal eigenvalues come in conjugate pairs and the only real
eigenvalue on \(B_{q}\) is \(- 1\). Replacing the representation by the
contragredient preserves the symplectic component.

\subsection*{14.1. A sign criterion}

Let \(\pi\) forget the real trivialization in relative \(K_{0}\) and
\(\hat{\partial}\) be the extended boundary. The real reduced norms are
precisely the central units positive in every symplectic component.
Their ordinary boundaries map to zero under \(\pi\). Thus
\(\pi\hat{\partial}\) only sees these signs. For rational central \(t\)
the class \(\pi\hat{\partial}(t)\) is represented in (22) by the
diagonal finite idèle \(t\), up to transition direction. Indeed in
Burns--Flach (2001), Lemma 9, (44), take the rational correction
\(t^{- 1}\).

\section*{15. The class and the passage to arbitrary fields}

Use the notation of Breuning--Burns (2007), §4. Write \(\psi^{\ast}\)
for the involution of the relative group and \(\sharp\) for the central
involution. Their definition following Conjecture 4.1 and Proposition
4.4(iii) give
\[\psi^{\ast}T\Omega_{0} = \hat{\partial}(\zeta_{S}^{\ast}(0)^{\sharp}) - \chi_{G}\left( P_{S}, - \operatorname{Reg}_{S} \right),\]
\[\pi\psi^{\ast}T\Omega_{0} = W(L/{\mathbb{Q}}) - \Omega_{3}(L/{\mathbb{Q}})\text{ . }\]
The image of the refined Euler characteristic is \(\Omega_{3}\).
Consequently
\[\pi\hat{\partial}(\zeta_{S}^{\ast}(0)^{\sharp}) = W(L/{\mathbb{Q}})\text{ . }\quad(24)\]
By §14.1 this class is killed by 2, since squaring makes all symplectic
components positive. It is also fixed under duality. For example use the
identity
\(\psi^{\ast}\hat{\partial}(x) = - \hat{\partial}(x^{\sharp})\), the
compatibility with forgetting, and self-duality of symplectic
representations.

Combining (23) and (24) gives
\(\pi\hat{\partial}(t) = W(L/{\mathbb{Q}})\). Thus the idèle of §13.3
represents \(W\), unaffected by inversion or contragredient. With (13)
this yields
\[- \Omega_{3}(L/{\mathbb{Q}})^{\vee} = W(L/{\mathbb{Q}}),\quad\Omega_{3}(L/{\mathbb{Q}}) = W(L/{\mathbb{Q}})\text{ . }\]

\subsection*{15.1. Descent}

Now take any finite Galois extension \(L/K\) of number fields. Let \(N\)
be the compositum of the absolute normal closure of \(L\) with
\({\mathbb{Q}}(i)\). Put \(J = \operatorname{Gal}(N/{\mathbb{Q}})\),
\(H = \operatorname{Gal}(N/K)\), \(B\prime = \operatorname{Gal}(N/L)\).
The case proved above gives \(\pi T\Omega_{0}(N/{\mathbb{Q}}) = 0\), by
the equivalence in Proposition 4.4(iii). By Remark 4.2 the relative
element is compatible with restriction to \(H\) and then passage to
\(H/B\prime\). These maps commute with forgetting the real
trivialization, by restriction and extension of scalars on projectives.
Hence \(\pi T\Omega_{0}(L/K) = 0\). The same proposition proves the
stated equality for \(L/K\). \ensuremath{\square}

The argument concludes in the locally free class group. It does not
establish vanishing of the relative element, the lifted root number
conjecture, or the entire equivariant Tamagawa number conjecture. The
implication uses A1 and A2 as external inputs throughout §§10--15.

\section*{Appendix. Checks on the comparison}

\subsection*{A.1. Functorial cones}

Use the category of diagrams of complexes for each finite diagram used
in §§2--6. The diagram of localization and restriction can be computed
by functorial resolutions or derived pullback maps. A single morphism in
the derived category is represented by an actual arrow after
replacements. For the square in §5 choose homotopically projective
replacements of its source row. Equality of the two composites then
supplies a homotopy. A map of cones on the vertical arrows is obtained
by using that homotopy in the off-diagonal block. Its restrictions give
the prescribed maps on the lower row of cohomology and, by projection,
on the upper row. In particular taking the cofiber of the inclusion of
\(J_{\infty}\) yields a boundary square in the derived category. It
gives the claimed formula for \(\lambda\rho\) for any choice of this
homotopy.

The fiber of an arrow \((A \rightarrow B)\) commutes with a shift by one
via \((x,h) \mapsto (x, - h)\). For surjections concentrated in a single
degree the inclusion of the kernel uses \((x,0)\), so the suspension
isomorphism changes no kernel coordinate. This justifies the restriction
of both the dimension shift and \(\alpha\) to kernels in (5). The
opposite extension convention changes the \(X\) marking globally.

\subsection*{A.2. Action on dual cochains}

On the unsimplified target \(\operatorname{Hom}(R,I\prime)\) the left
action is
\[(a \cdot f)(r){= ( - 1)}^{|a|\left( |f| + |r| \right)}f\left( r\operatorname{\smile}a \right)\text{ . }\]
With the formula of §7.1 the exponent for \(a \cdot \psi(t)\) is
congruent to \(\left( |a| + |t| \right)|r|\) modulo 2. This proves the
module assertion without graded commutativity on cochains. At infinity
precomposition with restriction is linear for the same rule. Taking
derived \(H\)-invariants gives module actions by group cup products.
Only even-degree classes are used for the projectors.

\subsection*{A.3. A check at a singular Euler factor}

For the trivial representation and one finite prime \(q\), the rational
cone of §12 has column \(( - 1, - 1)\) on the real and finite constants.
In the quotient the real coordinate is the negative of the finite
coordinate, and the finite degree-one vector evaluates on \(q\) to
\(+ 1\). This agrees with the example after XV.A, Proposition 2.2. It
checks the order of the local terms but is not used to infer the
comparison at 2.

\section*{A.4. Interchanging the two cones}

Here is a direct check of the identification used in (12). Put
\(F_{m}D = \operatorname{cone}(m:D \rightarrow D)\) with \(m = p^{a}\). For
\(f:A \rightarrow B\) the natural interchanges have the following
coordinates.
\[F_{m}\operatorname{cofib}(f) \rightarrow \operatorname{cofib}\left( F_{m}f \right),\quad\left( (b,x),(b\prime,x\prime) \right) \mapsto \left( (b,b\prime),(x, - x\prime) \right),\]
\[F_{m}\operatorname{fib}(f) \rightarrow \operatorname{fib}\left( F_{m}f \right),\quad\left( (x,b),(x\prime,b\prime) \right) \mapsto \left( (x,x\prime),(b, - b\prime) \right)\text{ . }\]
The sign occurs in the component shifted twice. For the first
interchange the differential before reordering has coordinates
\[(db + fx + mb\prime, - dx + mx\prime, - db\prime - fx\prime,dx\prime)\text{ . }\]
Applying the reorder gives exactly the differential of the image. For
the second they are
\[(dx + mx\prime,fx - db + mb\prime, - dx\prime, - fx\prime + db\prime)\text{ . }\]
Again reordering changes the sign of the fourth coordinate. These maps
commute with the transition on the second reduction variable.

Write \(j_{f}:B \rightarrow \operatorname{cofib}(f)\) for inclusion. The
natural quasi-isomorphism
\(A \rightarrow \operatorname{fib}\left( j_{f} \right)\) sends \(x\) to
\(\left( fx,(0,x) \right)\). Its reduction on a pair \((x,x\prime)\)
first gives the two copies of this expression. The fiber interchange
changes the second copy of \((0,x\prime)\) to \((0, - x\prime)\). The
cofiber interchange then changes the sign of \(- x\prime\) once more.
The resulting formula is therefore
\[(x,x\prime) \mapsto \left( (fx,fx\prime),\left( 0,(x,x\prime) \right) \right)\text{ . }\]
In particular the global map of §9.1 has no extra sign even on the
second reduction variable where the Kummer cocycles live.

\subsection*{A.5. An inventory of signs}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2444}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.5333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2222}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Input & Calculation & Output \\
Units & Kummer root and (12) in degree 2 & \(+ 1\) \\
Places & Connecting arrow, §9.3 & \(- 1\) \\
Places & Bidual evaluation in degree 1 & \(- 1\) \\
Both & Map (14) used in §§10--15 & \(+ 1\) \\
\end{longtable}

The negative diagonal in (19) comes separately from the filled cone. It
is already part of the rational comparison in XV.A.


\begin{thebibliography}{BF98}

\bibitem[XV.A]{XV.A} \textbf{OpenAI.}
\href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/XV.A/README.md}{Signed
special values of Artin L-functions}. \emph{The arithmetic tensor
curve}, XV.A, 30 December 2026.
\href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/XV.A/paper.tex\#L234-L271}{Theorems
1.1--1.2},
\href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/XV.A/paper.tex\#L554-L644}{weight-zero
conventions},
\href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/XV.A/paper.tex\#L854-L1078}{Proposition
2.2 and its cone}. Source blob prefix 77971808d581. The two assertions
in §10 are taken as hypotheses.

\bibitem[XV]{XV} \textbf{OpenAI.}
\href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/XV/README.md}{Leading
terms and arithmetic volumes for abelian varieties}. Same series, XV.
Section 6, Definition 11.1 and Proposition 11.4. Source blob prefix
90df6438120a. See the \href{https://github.com/openai/math}{project
repository} for review information.

\bibitem[Kot]{Kot} \textbf{R. E. Kottwitz.}
\href{https://arxiv.org/abs/1401.5728}{B(G) for all local and global
fields}. arXiv:1401.5728, §§6 and 8. Lemmas 6.2--6.3 for the canonical
triple and the proof of Lemma 8.3 for the inflation law.

\bibitem[ADT]{ADT} \textbf{J. S. Milne.}
\href{https://www.jmilne.org/math/Books/ADTnot.pdf}{Arithmetic Duality
Theorems}, second edition, 2006. I, §2 and Theorem 4.10(c). II, Remark
2.2(a), Proposition 2.9 and Corollary 3.3.

\bibitem[BB07]{BB07} \textbf{M. Breuning and D. Burns.}
\href{https://doi.org/10.1112/S0010437X07002874}{Leading terms of Artin
L-functions at s = 0 and s = 1}. \emph{Compositio Mathematica}
\textbf{143} (2007), §§2.1.4, 4. Remark 4.2, Proposition 4.4(iii) and
Remark 4.5.

\bibitem[BF01]{BF01} \textbf{D. Burns and M. Flach.}
\href{https://ftp.gwdg.de/pub/misc/EMIS/journals/DMJDMV/vol-06/21.pdf}{Tamagawa
numbers for motives with (non-commutative) coefficients}.
\emph{Documenta Mathematica} \textbf{6} (2001), 501--570. Lemma 9,
equation (44).

\bibitem[BF03]{BF03} \textbf{D. Burns and M. Flach.}
\href{https://doi.org/10.1353/ajm.2003.0014}{Tamagawa numbers for
motives with (non-commutative) coefficients, II}. \emph{American Journal
of Mathematics} \textbf{125} (2003), 475--512. Diagram (32).

\bibitem[BF98]{BF98} \textbf{D. Burns and M. Flach.}
\href{https://doi.org/10.1353/ajm.1998.0047}{On Galois structure
invariants associated to Tate motives}. \emph{American Journal of
Mathematics} \textbf{120} (1998), 1343--1397. Historical comparison
only. The markings around (69) are not an input.
\end{thebibliography}
\end{document}